\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}

\newcommand{\D}{\mathcal D}
\title{Sharp finite-sample inversion of two exponentially weighted positive polynomial spectra}
\author{Lin Tao}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study an exact calibrated hyperbolic two-branch observation model with independently unknown positive polynomials of degree at most \(K\). Every fixed set of \(2K+2\) distinct common sampling frequencies identifies the exponential shift, with sharp deterministic absolute-error risk of order \(\delta^{1/(2K+1)}\). The upper modulus follows from a singularly rescaled divided-difference matrix whose limiting inverse is a factorial Vandermonde; it is uniform over coefficient degeneracies. Classical diagonal exponential Pad\'e approximants give legal positive near-aliases on the entire band. For every fixed menu of at most \(2K+1\) frequencies we construct exact positive aliases in both branches. This is an exact mathematical surrogate, not a detector or propagation-law assertion.
\end{abstract}
\section{Model and result}
Fix \(0<a<b<\infty\), an integer \(K\ge0\), and a compact interval \(J\subset\mathbb R\) of positive length. The shift \(\xi\in J\) is unknown. Independent real polynomials \(P_+,P_-\) have degree at most \(K\), fixed finite coefficient caps, and uniform bounds \(0<m\le P_\pm(f)\le B<\infty\) on \([a,b]\). Assume each legal coefficient set contains a neighborhood of a particular positive constant polynomial \(c_\pm\); the constants may differ. The stipulated observations are
\begin{equation}
 E_\pm(f)=I(f)\pm V(f)=e^{\pm\xi f}P_\pm(f).
 \label{model}
\end{equation}
For a fixed finite set \(Z\subset[a,b]\) of distinct common frequencies, each raw component \(I,V\) is measured with arbitrary absolute error at most \(\delta\). Let \(R_Z(\delta)\) be the infimum over estimators of worst absolute error in \(\xi\) over all legal worlds and these errors. Supremum norms on the two raw and two branch components obey
\(\|\Delta(I,V)\|\le\|\Delta(E_+,E_-)\|\le2\|\Delta(I,V)\|\).
These relations hold on any menu and the entire band.
\begin{theorem}\label{main}
For every fixed \(Z\) with at least \(2K+2\) distinct frequencies, there is \(c_Z>0\) such that every two legal worlds satisfy
\begin{equation}
 \|E_+-\widetilde E_+\|_{\ell^\infty(Z)}
 \ge c_Z|\xi-\widetilde\xi|^{2K+1}.
 \label{modulus}
\end{equation}
Consequently \(R_Z(\delta)\asymp_Z\delta^{1/(2K+1)}\) as \(\delta\downarrow0\). The lower bound holds independently of the menu, even for the entire continuous band with the same uniform deterministic noise. Every fixed menu of at most \(2K+1\) frequencies admits two legal worlds with exactly equal raw records and distinct arbitrarily close shifts. Thus \(2K+2\) is the minimal fixed common-frequency count for exact identification.
\end{theorem}
Constants may depend on the fixed menu and prior; there is no assertion of uniformity under coalescing frequencies. The positivity floor suffices for the upper bound, whereas the lower and exact aliases use constant interior slack.
\section{Exact identification and singular separation}
It suffices to use \(2K+2\) tags \(f_0<\cdots<f_{2K+1}\). For two shifts \(\xi,\xi+t\), put \(x=f-f_0\), \(x_j=f_j-f_0\). Multiplying the plus difference by the bounded exponential \(e^{-\xi f}\) gives
\begin{equation}
 g(x)=p(x)-e^{tx}q(x),\quad
 p(x)=P_+(f_0+x),\quad q(x)=e^{tf_0}\widetilde P_+(f_0+x).
 \label{g}
\end{equation}
Here \(q(0)\ge c_0>0\) uniformly and both degrees are at most \(K\).
If \(t\ne0\), \(g^{(K+1)}=-e^{tx}(\partial_x+t)^{K+1}q\).
The operator \(\partial_x+t\) preserves polynomials of degree at most \(K\) and multiplies the leading coefficient of every nonzero polynomial by \(t\). Hence the remaining polynomial is nonzero. Were \(g\) zero at \(2K+2\) distinct tags, Rolle's theorem would force \(K+1\) distinct zeros of this derivative, a contradiction. Compactness of the coefficient closure (which retains the positivity bounds) and \(J\) now gives a uniform positive minimum discrepancy on pairs with \(|t|\ge t_0>0\). It remains to control the singular diagonal.

For prefix divided differences write
\[
 \D_k h=[x_0,\ldots,x_k]h
 =\sum_{\ell=0}^k\frac{h(x_\ell)}{\prod_{j\ne\ell}(x_\ell-x_j)}.
\]
These bounded functionals on fixed sample values annihilate polynomials of degree below \(k\) and give \(\D_k x^k=1\), by the leading coefficient of Lagrange interpolation.
For \(k=K+1,\ldots,2K+1\) and \(j=0,\ldots,K\), the exponential series yields
\begin{equation}
 \D_k(e^{tx}x^j)=t^{k-j}B_{kj}(t),\qquad
 B_{kj}(0)=\frac{1}{(k-j)!}.
 \label{B}
\end{equation}
Indeed all Taylor terms of degree below \(k-j\) vanish, and the first surviving coefficient is \(1/(k-j)!\). Thus \(B_{kj}\) extends analytically over \(t=0\), for either sign.
Multiplying each limiting row by \(k!\) gives \(k(k-1)\cdots(k-j+1)\) (empty product one). The columns are monic polynomials of consecutive degrees \(0,\ldots,K\), evaluated at \(K+1\) distinct integers; the matrix is invertible by ordinary polynomial interpolation. Therefore \(B(t)^{-1}\) is uniformly bounded near zero.

With \(q(x)=\sum_{j=0}^K q_jx^j\), \(d_k=\D_k g\), polynomial annihilation gives the exact rescaling
\begin{equation}
 B(t)(t^{-j}q_j)_{j=0}^K=(-t^{-k}d_k)_{k=K+1}^{2K+1}.
\end{equation}
For \(0<|t|\le1\) sufficiently small, the first unknown obeys
\[
 c_0\le |q_0|\le C|t|^{-2K-1}\max_k|d_k|
 \le C_Z|t|^{-2K-1}\max_j |g(x_j)|.
\]
The lower bound at the first tag, not a highest-degree coefficient, makes this estimate uniform through degree collapse, including \(K=0\). Undoing the exponential multiplier and combining with the compact off-diagonal estimate proves \eqref{modulus}.

A minimum of the maximum raw residual over the compact prior closure exists. The true world is feasible within \(\delta\), so the fitted record differs from it by at most \(2\delta\) in raw norm and \(4\delta\) in branch norm. Equation \eqref{modulus} bounds the absolute shift error by \((4\delta/c_Z)^{1/(2K+1)}\). A deterministic selection suffices; for positive noise a countable dense approximate minimizer with an additional \(\delta\) tolerance gives the same rate. At zero noise every compatible world has the same shift.
\section{Matching lower bound by positive Pad\'e pairs}
Define
\[
 A(z)=\sum_{j=0}^K a_j z^j,\qquad
 a_j=\frac{(2K-j)!}{(2K)!}\binom Kj,\qquad Q(z)=A(-z).
\]
The classical diagonal exponential Pad\'e relation \cite{CS} is
\begin{equation}
 e^zQ(z)-A(z)=O(z^{2K+1}).
 \label{pade}
\end{equation}
For completeness, for \(0\le m'\le 2K\) the coefficient of \(z^{m'}\) in \(e^zQ\) equals \((2K-m')!/(2K)!\) times
\[
 \sum_{j=0}^K (-1)^j\binom Kj\binom{2K-j}{2K-m'}.
\]
This is the coefficient of \(u^{2K-m'}\) in
\(\sum_j(-1)^j\binom Kj(1+u)^{2K-j}=u^K(1+u)^K\).
Out-of-range binomial coefficients are zero; the result is \(a_{m'}\) for \(m'\le K\) and zero otherwise. All terms through degree \(2K\) cancel, proving \eqref{pade}.

Choose \(\xi_0\) interior to \(J\) and the legal constant baselines \(c_\pm\). For small \(t>0\) use
\[
\begin{array}{c|cc}
 &P_+&P_-\\ \hline
 \xi_0&c_+A(tf)&c_-A(-tf)\\
 \xi_0+t&c_+Q(tf)&c_-Q(-tf).
\end{array}
\]
All four polynomials tend in coefficient norm to the respective constant baselines, so they are legal by interior slack, and both shifts are legal. Equation \eqref{pade} gives a uniform \(O(t^{2K+1})\) discrepancy on the entire band in each signed branch after multiplication by \(c_\pm e^{\pm\xi_0 f}\). The raw norm has the same bound. For a sufficiently small fixed \(c>0\), take \(t=c\delta^{1/(2K+1)}\); their arithmetic midpoint is an admissible noisy record in both worlds on the entire band. Any estimate at the midpoint makes absolute error at least \(t/2\) in one world. This proves the matching lower independently of tag placement. The same triangle inequality in expectation gives the lower for randomized estimators under worst expected absolute error. For \(K=0\) the approximants are both one.
\section{Exact aliases below the threshold}
Enlarge a menu of fewer than \(2K+1\) distinct tags to that count, if needed. For \(K=0\) match at the sole tag by rescaling the second constants by \(e^{\mp t f_0}\). For \(K\ge1\) center the \(2K+1\) tags at \(f_0\), as before. For one branch and legal constant \(c\), seek
\[
 q^{\rm cen}(t,x)=c\left(1+\sum_{j=1}^K t^jb_j(t)x^j\right).
\]
Demand that \(e^{tx}q^{\rm cen}\) have vanishing higher Newton coefficients at all tag prefixes \(k=K+1,\ldots,2K\). By \eqref{B}, this is exactly
\[
 \sum_{j=1}^K B_{kj}(t)b_j(t)=-B_{k0}(t).
\]
At zero, multiply row \(k\) by \(k!/k\). The reduced columns become monic falling factorials of \(k-1\) of degrees \(j-1\), so the square limit is invertible. Small real \(t\) of either sign therefore admits unique bounded analytic \(b_j(t)\). Interpolate the first \(K+1\) values of \(e^{tx}q^{\rm cen}\) by the degree-\(K\) polynomial \(p^{\rm cen}\). Since higher Newton coefficients vanish, it matches the remaining tags exactly. Both centered polynomials tend in coefficient norm to \(c\), by boundedness of \(b_j\) and continuity of fixed-node interpolation. In original frequencies take
\[
 P(f)=p^{\rm cen}(t,f-f_0),\qquad
 \widetilde P(f)=e^{-tf_0}q^{\rm cen}(t,f-f_0).
\]
Then \(P(f_j)=e^{tf_j}\widetilde P(f_j)\). Apply this with \(t\) for the plus branch and \(-t\) for the minus branch, using the respective positive baselines. For sufficiently small nonzero \(t\) all coefficients remain legal and shifts \(\xi_0,\xi_0+t\) belong to \(J\). Both raw records match at every tag, completing Theorem~\ref{main}.

For example at \(K=1\), centered nodes \(0,1,3\) and \(u=e^t\), set \(q(x)=1+Ax\) and \(p(x)=1+[u(1+A)-1]x\), where
\[
 A=-\frac{(u-1)(u+2)}{3u(u+1)}.
\]
The identity \(u^3(1+3A)=3u(1+A)-2\) gives exact matching; both polynomials tend to one. Positive frequencies are obtained by shifting the centered nodes, as above.
\section{Scope and conclusion}
The factorial matrix proves the uniform modulus for fixed distinct tags, rather than merely a zero-count statement. The Pad\'e coefficient identity is classical; Cullinan and Scheel \cite{CS}, Sec.~1, Eqs.~(1.0.1)--(1.0.3), use the same normalized diagonal approximation for truncated exponentials for a different arithmetic purpose. Here it supplies a legal simultaneous two-branch minimax lower in the stipulated inverse problem. Exact rational and high-precision diagnostics in the accompanying script illustrate the matrix and alias identities but are not needed for the proofs.

No claim is made for a physical Chern--Simons transfer, phase-transition source spectra, actual detector, unknown calibration, correlated polynomial branches, adaptive count optimality, random-noise rates, growing \(K\), or constants uniform under tag coalescence. The exponent concerns absolute rather than squared error. Without interior slack the matching lower need not hold.

\paragraph{Acknowledgment.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. All claims are confined to the stated model. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}